\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,booktabs,tikz,hyperref}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\conv}{\operatorname{conv}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\R}{\mathbb R}

\author{Pragyaan Gaur}
\address{Department of Physics, National Institute of Technology Agartala, Jirania, Agartala, Tripura 799046, India}
\email{pragyaangaur12@gmail.com}
\date{15 December 2026}
\begin{document}
\newcommand{\E}{\mathbb E}
\newcommand{\HH}{\mathcal H}
\newcommand{\sphere}{\mathbb S}
\newcommand{\D}{\mathcal D}
\title[A strict bound for connected sets]{A strict determinant bound for convex hulls\\ of connected sets of finite length}
\begin{abstract}
We prove that, in each dimension at least three, the
maximum of the spherical determinant functional in Tilli's
inequality gives a strictly larger constant than is required
for connected sets. In three dimensions we obtain
$36\,\vol_3(\conv E)\le(\pi/8-10^{-11})\HH^1(E)^3$.
The same bound holds for rectifiable curves with their
parametrized length. We replace a short subtree by an
average of signed pairs of its edges. This preserves an
upper bound for all its projected widths while reducing
the mass of the direction measure. A moment estimate
controls the loss in terms involving several subtree edges.
\end{abstract}
\maketitle

\section{The two extremal constants}
Let $\sigma$ be uniform probability on $\sphere^{d-1}$ and
$\kappa_d$ the volume of the Euclidean unit ball. Write
\[
 c_d=\int |u_1|\,d\sigma(u),\qquad
 T_d=d!\,\kappa_d(c_d/2)^d.
\]
For a finite positive measure $\mu$ on the sphere let
\[
 \D(\mu)=\int |\det(u_1,\ldots,u_d)|\,
                         d\mu(u_1)\cdots d\mu(u_d),
\]
where here the $u_i$ denote vectors. Use $\D(\mu_1,\ldots,\mu_d)$
for the multilinear version and superscripts in brackets
for repeated arguments. The maximum over probability
measures is $T_d$. This also follows by iterating the
$p=1$ inequalities of Brazitikos, Carbery and McIntyre
\cite[Theorem 1.2]{BCM}. We include the short zonoid argument
because we need stability information as well.

Tilli \cite{T} bounds the volume of the convex hull of
a continuum of length $L$ by $L^d\D(\mu)/(d!)^2$ for
its probability distribution of tangent directions. One
can therefore ask separately for the determinant maximum
and for the optimal geometric constant. See
 \cite[II.4]{K} and Gori \cite{G} for the connection
with finite systems of segments and with Zalgaller's
problem on space curves.

\begin{theorem}\label{main}
For every $d\ge3$ there is $\epsilon_d>0$ such that
every compact connected $E\subset\R^d$ of finite length
$L=\HH^1(E)$ satisfies
\[
             (d!)^2\vol_d(\conv E)\le(T_d-\epsilon_d)L^d .
\]
In dimension three one can take $\epsilon_3=10^{-11}$.
\end{theorem}
The bound with parametrized length for rectifiable curves
follows by taking the image. The restriction $d\ge3$ is
necessary, since a semicircle gives equality with $T_2$.
For $d=3$, $c_3=1/2$ and $T_3=\pi/8$. The improvement
in the constant is small. In particular the theorem does
not establish the conjectured value $1/(18\sqrt3\pi)$
for the ratio of volume to length cubed. Our aim is to
separate the geometric supremum strictly from the
determinant estimate even when arbitrarily fine branching
is allowed.

\section{Measures close to the determinant maximum}
The centrally symmetric zonoid $Z_\mu$ has support
function
\[
          h_\mu(x)=\tfrac12\int|\langle x,u\rangle|\,d\mu(u).
\]
For atomic measures this is a sum of centred segments,
and $\D(\mu)=d!\vol_d(Z_\mu)$ by the zonotope formula.
One can see the formula by adding a segment, whose
volume increment is its length times the perpendicular
projection volume, and inducting on dimension. The
formula passes to weak limits by uniform convergence
of support functions, using their uniform Lipschitz
bounds for bounded masses. Averaging over rotations sends
a probability measure to $\sigma$ and its zonoid to the
ball of radius $c_d/2$. Brunn--Minkowski applied to finite
averages and then to the limit gives
\begin{equation}\label{zonoid}
                \D(\mu)\le T_d\,\mu(\sphere^{d-1})^d .
\end{equation}

Write $J(\mu)=\iint\sqrt{1-\langle u,v\rangle^2}\,
d\mu(u)d\mu(v)$. For a probability measure set
$M_l(\mu)=\int u^{\otimes 2l}\,d\mu(u)$ with the Euclidean
tensor norm. Put
\[
          b_l=4^{-l}\binom{2l}{l},\qquad a_l=b_l/(2l-1)
                   \quad(l\ge1).
\]
The expansion of $1-\sqrt{1-z}$ and rotational invariance
give
\begin{equation}\label{energy}
 J(\sigma)-J(\mu)=\sum_{l\ge1}a_l
                 \|M_l(\mu)-M_l(\sigma)\|^2 .
\end{equation}
Indeed $\langle M_l(\sigma),M_l(\mu)\rangle$ is independent
of the probability measure $\mu$ and equals
$\|M_l(\sigma)\|^2$. The series has nonnegative terms
before integration in the expansion of $1-J$, including
at $z=1$ by monotone convergence.

\begin{lemma}\label{near}
If $\D(\mu_i)\to T_d$ for probability measures, then
$J(\mu_i)\to J(\sigma)$. For $d=3$ we have the explicit
estimate
\[
      0\le J(\sigma)-J(\mu)\le 2(T_3-\D(\mu)).
\]
\end{lemma}
\begin{proof}
For $0\le t\le1$, Brunn--Minkowski gives
\[
 \D((1-t)\mu+t\sigma)^{1/d}
 \ge (1-t)\D(\mu)^{1/d}+tT_d^{1/d}.
\]
Along the sequence the polynomials inside the root
therefore converge to the constant $T_d$. Interpolation at
$d+1$ distinct points gives convergence of all coefficients,
in particular $\D(\mu_i^{[2]},\sigma^{[d-2]})\to T_d$ in
the Bernstein basis. This mixed integral is a positive
constant times $J(\mu_i)$ by conditioning on the first
two vectors and rotating their plane. For $d=3$ that
constant is $1/2$. The polynomial at the left before
taking the root is at least its value at zero, so its
right derivative there is nonnegative. This gives
$J(\mu)/2\ge\D(\mu)$, as required.
\end{proof}

\section{Pairing the edges of a subtree}
We use an abstract finite tree with straight edges in
$\R^d$, allowing intersections. Normalize its total edge
length to one. Let $\mu$ put the length of each edge at
its unit direction, with arbitrary orientations. Fix
$0<p<1$. Choose a connected subtree of length exactly $p$
by growing from a root and subdividing the last edge if
necessary. Call this subtree $C$. Write
\[
                 \mu=\tau+p\nu ,
\]
where $\nu$ is its probability distribution of directions
and $\tau$ has mass $1-p$. Retain edge labels even when two
directions coincide. Independently choose edges of $C$
twice, proportionally to their lengths, with unit vectors
$U,V$. Choose a sign $\epsilon$ so that $U,\epsilon V$
have consistent orientations along a path containing both
edges. This relative sign is independent of the choice of
path, since the tree has unique paths. For a repeated edge
use $\epsilon=1$. Define
\[
                 W=(U+\epsilon V)/2 .
\]
Represent $W$ on the sphere by mass $|W|$ at $W/|W|$,
using zero measure when $W=0$. Let $\rho$ be the expectation
of this random measure. Set
\[
 \nu'=\tfrac12(\nu+\rho),\qquad
 q^2=\E(1-\langle U,V\rangle^2),\qquad q\ge0 .
\]

\begin{lemma}\label{width}
For every linear functional $f$ the width of $C$ in that
functional satisfies
\begin{equation}\label{contract}
 \max_C f-\min_C f\le p\int |f|\,d\nu',
 \qquad \nu'(\sphere^{d-1})\le1-q^2/16 .
\end{equation}
\end{lemma}
\begin{proof}
Choose the path $P$ between vertices realizing the two
extremes. For an oriented edge direction $U$ let $a(U)$
be its projected increment per unit length along $P$,
taken from minimum to maximum, or zero off $P$. The
expectation of $a(U)$ is the width divided by $p$.
Put $x=f(U)$ and $y=\epsilon f(V)$. Then
\[
 a(U)+a(V)\le\frac{|x|+|y|+|x+y|}{2}.
\]
When both edges occur, the left side is at most $|x+y|$
by the relative orientation rule. When just one occurs
the right side is at least either absolute value by the
triangle inequality. Taking expectations proves the
width assertion, as $x+y=2f(W)$.

For $z=\epsilon\langle U,V\rangle$ we have
$2|W|^2=1+z$. Consequently
\[
 \frac{1-|W|}{2}\ge\frac{1-z}{8}\ge\frac{1-z^2}{16}.
\]
Averaging proves the mass estimate.
\end{proof}

The point of taking the relative sign before choosing the
functional is that one measure bounds all the widths at
once. The vectors represented by $\nu'$ need not be edges
of a connected object.

\section{Separating the terms with just one subtree edge}
Write $V_d$ for the volume of the convex hull of the tree
and $B=(d!)^2 V_d$.
\begin{lemma}\label{peel}
With $\mu'=\tau+p\nu'$,
\begin{align}
 B &\le \D(\mu),\label{standard}\\
 B &\le \D(\mu')+
    \sum_{j=2}^d \binom dj (1-2^{-j})p^j
             \D(\nu^{[j]},\tau^{[d-j]}).\label{peeling}
\end{align}
\end{lemma}
\begin{proof}
In dimension $l$ attaching a leaf edge $v$ increases hull
volume by at most $|v|/l$ times the $(l-1)$-volume of
the old hull projected perpendicular to $v$. To see this,
sum the pyramids over the visible facets. Their heights
are at most the positive normal components of $v$ since
its initial point is in the old hull. The projected bases
have disjoint interiors. For a lower-dimensional hull the
claim follows directly from the pyramid formula or by
continuity.

Order the edges starting with $C$ so that all prefixes
are subtrees. Apply the leaf estimate successively and
repeat it in each projection using the induced prefix
order. At dimension one bound the width by the sum of
absolute increments. This gives $d!V_d$ at most the sum
of absolute determinants over unordered $d$-subsets of
edges. Each subset occurs once, in decreasing order, with
the product of successive projected lengths equal to its
absolute determinant. Zero projections contribute zero
when selected. Multiplying by $d!$ gives \eqref{standard}.

For the refinement fix any $d-1$ selected edges outside
$C$. At the final width estimate the remaining prefix
contains $C$. Its width is at most the width of $C$ plus
the sum of absolute projections of the remaining outside
edges, by adding one attached segment at a time. Use
Lemma~\ref{width} for the first term. After multiplication
by the successive projected lengths this is the same as
integrating the last absolute determinant against $p\nu'$.
All selections already involving a subtree edge before
the width estimate are left unchanged. Thus the terms with
exactly one subtree edge in the multilinear expansion of
$\D(\mu)$ can use $\nu'$ in place of $\nu$. Terms with
no subtree edges are unchanged. For each $j\ge2$ the
corresponding integral using $\nu'$ is at least $2^{-j}$
times the original integral by positivity. This proves
\eqref{peeling}.
\end{proof}

For $j\ge2$, two subtree directions provide a factor
$\sqrt{1-\langle U,V\rangle^2}$ in the absolute determinant,
with remaining factors bounded by one. Cauchy--Schwarz
therefore bounds each integral in \eqref{peeling} by $q$.
In particular
\begin{equation}\label{basic}
       B\le T_d(1-pq^2/16)^d+2^d p^2 q .
\end{equation}

\section{Why the gap is uniform}
Suppose a sequence of unit trees has $B\to T_d$. By
\eqref{standard} and Lemma~\ref{near}, \eqref{energy}
implies convergence of each even moment tensor to its
uniform value. In particular for every fixed $l$,
uniformly in unit $u$,
\[
 \int\langle u,v\rangle^{2l}\,d\mu(v)
          \le \frac{1}{2l+1}+o(1).
\]
Indeed the uniform moment is
$\prod_{i=1}^l(2i-1)/(d+2i-2)$ by slicing the sphere
and integrating by parts, and $d\ge3$.

Choose a small fixed $p$ and $l=\lceil1/p\rceil$.
Averaging this estimate over $u$ drawn from $\nu$, and
retaining just $p\nu$ inside the integral, gives
\[
             p(1-lq^2)\le\frac{1}{2l+1}+o(1)
\]
by Bernoulli's inequality. In particular $q^2\ge p/5$
eventually for $p<1/2$. By \eqref{basic},
\[
             T_d-B\ge p q^2(T_d/16-2^d p/q).
\]
For $p$ small enough in terms of $d$, the bracket is at
least $T_d/32$. This contradicts convergence and proves
the strict gap for finite trees.

\subsection*{Passing to connected sets}
For clarity we give the finite approximation argument.
Take $m\ge2$ points of $E$. Cover $E$ by finitely many
open sets of diameters at most $\delta$ with sum of
diameters at most $L+\delta$. Such covers follow by
slightly enlarging a countable Hausdorff cover at a
smaller scale and using compactness. Discard sets missing
$E$. Their intersection graph on $E$ is connected. Attach
each of the $m$ points as a leaf to a covering set containing
it. Take a spanning tree and prune all leaves except the
specified points. On each remaining link between covering
sets choose a common point in $E$. At a covering set of
degree $a$ the incident links now specify $a$ points
including any prescribed leaves. Join them by $a-1$
segments inside their convex hull, with total length at
most $(a-1)$ times the diameter. The excess degree sum
$\sum(a-2)$ over covering vertices is $m-2$. This produces
a connected segment system spanning the points of total
length at most $L+(m-1)\delta$. It can be viewed as an
abstract tree by keeping repeated labels separate or by
taking a spanning tree. Let $\delta$ tend to zero, then
take successively finer finite nets in $E$. Continuity of
volume on compact convex sets proves the same bound for
$E$.

\section{An explicit saving in space}
Take $d=3$, $p=1/1600$ and $\delta=10^{-11}$. Suppose
$B>T_3-\delta$. Then Lemma~\ref{near} and
\eqref{standard} give $J(\sigma)-J(\mu)<2\delta$.

\begin{lemma}
Every subtree of length $p$ has $q\ge1/80$.
\end{lemma}
\begin{proof}
Otherwise $q^2<1/6400$. For $1600\le l\le2400$,
averaging over $u$ drawn from $\nu$ as before gives
\begin{align*}
 \|M_l(\mu)-M_l(\sigma)\|
 &\ge \int\langle u^{\otimes 2l},M_l(\mu)-M_l(\sigma)\rangle
                                                   \,d\nu(u)\\
 &\ge p(1-l/6400)-\frac1{2l+1}\ge\frac1{6400}.
\end{align*}
The last expression before the inequality is concave
in $l$ and the endpoint checks suffice. Also
$b_l\ge1/(2\sqrt l)$ by induction from $b_1=1/2$
using $b_{l+1}/b_l=(2l+1)/(2l+2)$.
Thus throughout this window $b_l\ge1/100$ and
$a_l\ge1/524288$. Equation \eqref{energy} now gives
\[
        J(\sigma)-J(\mu)\ge
         \frac{800}{524288\cdot6400^2}>2\delta ,
\]
a contradiction.
\end{proof}

The $l=1$ term of \eqref{energy} gives
$\|M_1(\mu)-M_1(\sigma)\|^2<4\delta$. In particular,
for every unit $x$,
\[
 \int |\langle x,u\rangle|\,d\tau(u)
 \le\left(\int \langle x,u\rangle^2\,d\mu(u)\right)^{1/2}
 \le \left(1/3+2\sqrt\delta\right)^{1/2}<0.59 .
\]
Use $x$ perpendicular to the two subtree directions
to obtain $\D(\nu,\nu,\tau)\le0.59q$. Collinear pairs
contribute zero. Hence \eqref{peeling} gives
\[
 B\le T_3(1-pq^2/16)^3+
              \left(\tfrac94\cdot0.59p^2+p^3\right)q .
\]
For $0\le x\le1/1600$ we have $1-(1-x)^3\ge2.99x$.
For $q\ge1/80$,
\[
 \delta+\left(\tfrac94\cdot0.59p^2+p^3\right)q
       <0.39\cdot2.99\,pq^2/16 ,
\]
as is seen by dividing by $q$ and checking at $1/80$.
Since $T_3>0.39$ this contradicts $B>T_3-\delta$.
Together with the finite approximation this proves
Theorem~\ref{main}.

\section{Comparison of bounds}
The paired measure controls widths. The estimate retains the higher-dimensional projection terms of the subtree. The cost of leaving these terms unchanged in
Lemma~\ref{peel} is why the proof uses only a small
subtree. For comparison, after multiplication by $36$
the helical lower example has value $2/(\sqrt3\pi)$,
still well below our bound.

The Lean file \texttt{Item20Strict.lean} checks the
pointwise pairing inequality, the mass saving, the
moment estimates and the numerical implication from the
last bound on $B$ to the strict inequality. The geometric
reduction, integration and approximation arguments have
not been formalized.

\end{document}